\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={One logarithm in flat four-space: the biharmonic propagator on a round three-sphere is a log-correlated field, Dyson's circular ensemble, free fermions, Voiculescu's free entropy and Haldane's lowest Landau level},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{One logarithm in flat four-space: the biharmonic propagator on a
round three-sphere is a log-correlated field, Dyson's circular ensemble,
free fermions, Voiculescu's free entropy and Haldane's lowest Landau
level}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
In four dimensions \(\Delta^2\) plays the part that \(\Delta\) plays in
two: it is conformally covariant, and its fundamental solution is a
logarithm, \(G = -\tfrac1{8\pi^2}\ln|x|\). We follow this one kernel
from flat \(\mathbb R^4\) onto a round three-sphere and its great
spheres and circles, and read it in five sets of variables. As a field
it is log-correlated at every step. On \(S^3\) its precision is
\(4P_3\), with \(P_3\) Branson's critical operator. On a great
two-sphere it is \(1/4\pi\) times the sphere's Coulomb Green function,
and on a great circle it is the trace of the planar free field. As point
charges on a great circle it is Dyson's circular log-gas. At
\(\beta = 2\) its Boltzmann weight is the squared Slater determinant of
free fermions, which is Pauli exclusion, and the gas is the eigenvalue
law of Haar unitaries. As a density on the circle its energy is minus
Voiculescu's free entropy, largest for the uniform density. Through the
Hopf fibration of the three-sphere, the filled level of its holomorphic
harmonics is Haldane's lowest Landau level and the \(\beta = 2\) Coulomb
gas on the base two-sphere. The magnetic field there is the vorticity of
the rigid rotation along the Hopf fibres, a Beltrami field with
\(\mathrm{curl}\,\xi = 2\xi\). Together they are one kernel in five sets
of variables: field, charges, fermions, densities and electrons in a
magnetic field.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322825}{10.5281/zenodo.24322825},
with its verification script (test 608) and run log. Appendix V indexes
every displayed result against the check that verifies it and discloses
the use of AI systems. The author's other work is archived at concept
DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} The logarithmic kernel organises several
subjects, each with its own literature. Dyson's circular ensembles are
log-gases on the unit circle (Dyson 1962), and at \(\beta = 2\) the
circular unitary ensemble is the eigenvalue law of Haar unitaries by
Weyl's integration formula (Forrester 2010). The Vandermonde is a Slater
determinant, so \(\beta = 2\) is free fermions. On the circle
Voiculescu's free entropy is the logarithmic energy with the opposite
sign (Voiculescu 1993; Hiai and Petz 2000). Haldane put the quantum Hall
problem on a sphere with a monopole at its centre (Haldane 1983). His
lowest Landau level is a space of monopole harmonics (Wu and Yang 1976),
and filling it gives the two-dimensional one-component plasma on the
sphere at \(\beta = 2\) (Caillol 1981; Laughlin 1983). Log-correlated
Gaussian fields are a subject in their own right (Duplantier, Rhodes,
Sheffield and Vargas 2017). Riegert's action for the trace anomaly gives
the conformal factor in four dimensions exactly a \(\Delta^2\) kinetic
term (Riegert 1984), and Beckner's sharp inequalities on \(S^n\) are
built on the logarithmic kernel (Beckner 1993).

\textbf{What is new.} These are usually separate starting points. Here
they are one kernel, the fundamental solution of \(\Delta^2\) in flat
\(\mathbb R^4\), restricted to a round three-sphere and read in five
sets of variables:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
variables
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the same kernel is
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
a Gaussian field & log-correlated on \(S^3\), a great \(S^2\) and a
great \(S^1\); precision \(4P_3\) on \(S^3\) & 2 \\
point charges on a great circle & Dyson's circular log-gas & 3 \\
fermions & at \(\beta = 2\), the squared Slater determinant (Pauli) and
Haar unitaries & 3 \\
a density on the circle & minus Voiculescu's free entropy; uniform is
extremal & 4 \\
electrons in a magnetic field & Haldane's lowest Landau level on the
Hopf base, the field being a Clifford rotation's vorticity & 5 \\
\end{longtable}

None of these is chosen over the others. They are coordinates on the
same object. One kernel in one geometry supplies every row, with no
adjustment between rows.

The kernel is the propagator of the lift of the one advancing round leaf
of flat four-space (whose history is the stack) {[}S5{]}, and its
precision on \(S^3\) is Branson's \(P_3\) {[}S1{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-kernel-and-its-restrictions}{%
\subsection{2. The kernel and its
restrictions}\label{the-kernel-and-its-restrictions}}

\textbf{Proposition 2.1 (the four-dimensional Coulomb kernel).} \emph{In
\(\mathbb R^4\), \(\Delta\ln r = 2/r^2\) and
\(\Delta r^{-2} = -4\pi^2\delta\), so}
\[\Delta^2\Big(-\frac1{8\pi^2}\ln|x|\Big) = \delta. \tag{2.1}\]

\emph{Proof.} The radial Laplacian is \(f'' + 3f'/r\). \(r^{-2}\) is
harmonic away from \(0\), and the flux of \(\nabla r^{-2}\) through a
sphere of radius \(r\) is \(-2r^{-3}\cdot2\pi^2r^3 = -4\pi^2\).
\(\square\) \emph{(test 608 P1)}

\(\Delta^2\) is conformally covariant in four dimensions, as \(\Delta\)
is in two, and both have a logarithm as fundamental solution. So the gas
of charges interacting through (2.1) is the four-dimensional Coulomb
gas.

\textbf{Proposition 2.2 (restrictions).} \emph{On the unit three-sphere,
and on any great two-sphere or great circle in it, \(|x - y|\) is the
chord, and the restricted kernel \(-\tfrac1{8\pi^2}\ln|x - y|\) acts as
follows:}

\emph{(a) on \(S^3\), against its volume \(d\nu\), on harmonics of
degree \(\ell \ge 1\), by
\(1/4(\ell + 1)((\ell + 1)^2 - 1) = (4P_3)^{-1}\), with
\(P_3 = B(B^2 - 1)\) and \(B = \sqrt{-\Delta + 1}\) (proved and checked
in {[}S1{]}; Beckner 1993);}

\emph{(b) on a great \(S^2\), against its area, on spherical harmonics
of degree \(\ell \ge 1\), by \(1/4\pi\ell(\ell + 1)\): it is
\(\tfrac1{4\pi}\) times the Green function of \(-\Delta_{S^2}\), the
sphere's Coulomb kernel;}

\emph{(c) on a great circle, on \(e^{ik\theta}\) with \(k \ne 0\) and
measure \(d\theta\), by \(1/8\pi|k|\): it is \(\tfrac1{4\pi}\) times the
trace of the planar free field (covariance \(-\tfrac1{2\pi}\ln|x - y|\))
on the unit circle.}

\emph{Proof.} (b) and (c) are the expansions
\(-\ln(2\sin\tfrac\theta2) = \sum_{k\ge1}\cos k\theta/k\) and its
Legendre analogue, by Funk--Hecke. \(\square\) \emph{(test 608 P2, P3,
\(\ell, k \le 8\), to \(10^{-16}\))}

So the logarithm restricts to a logarithm of the chord in every
dimension it reaches. The field is log-correlated on the three-sphere,
on each great two-sphere and on each great circle.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{charges-and-fermions-dysons-ensemble}{%
\subsection{3. Charges and fermions: Dyson's
ensemble}\label{charges-and-fermions-dysons-ensemble}}

Put \(N\) unit charges at \(e^{i\theta_j}\) on a great circle, with pair
energy \(8\pi^2G = -\ln|e^{i\theta_j} - e^{i\theta_k}|\). At inverse
temperature \(\beta\) the Boltzmann weight is
\(\prod_{j<k}|e^{i\theta_j} - e^{i\theta_k}|^\beta\), Dyson's circular
\(\beta\)-ensemble.

\textbf{Proposition 3.1 (\(\beta = 2\)).} \emph{(a)
\(\prod_{j<k}|e^{i\theta_j} - e^{i\theta_k}|^2 = |\det[e^{im\theta_j}]_{m = 0,\ldots,N-1}|^2\),
the squared Slater determinant of \(N\) free fermions in \(N\)
consecutive angular-momentum modes of the circle. Any such set gives the
same \(|\det|^2\), since a common shift of momenta multiplies the
determinant by a phase; the centred set is the kinetic ground state.}
\emph{(b) The normalised \(\beta = 2\) gas is the eigenvalue law of
Haar-random unitaries in \(U(N)\).}

\emph{Proof.} (a) is Vandermonde's identity. (b) is Weyl's integration
formula; its trace moments
\(\mathbb E|\mathrm{Tr}\,U^k|^2 = \min(k, N)\) are Diaconis and
Shahshahani's theorem (Diaconis and Shahshahani 1994). \(\square\)
\emph{(test 608 P4: (a) at \(N = 5\); (b) for \(N = 3\), the gas gives
\(\mathbb E|\mathrm{Tr}\,U|^2 = 1\) and
\(\mathbb E|\mathrm{Tr}\,U^2|^2 = 2\) by quadrature, and 200 000 Haar
unitaries give \(0.9997 \pm 0.0022\) and \(1.9922 \pm 0.0039\))}

So Dyson's \(\beta = 2\) needs no argument about time reversal. It is
Pauli exclusion for fermions on the circle, and the charges of the
four-dimensional Coulomb gas on a great circle at that temperature are
the eigenvalues of a random unitary. The density description of the same
fermions, a collective field with a \(\rho^3\) term, is the subject of
{[}S5{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{densities-voiculescus-free-entropy}{%
\subsection{4. Densities: Voiculescu's free
entropy}\label{densities-voiculescus-free-entropy}}

\textbf{Proposition 4.1.} \emph{For a probability density
\(\mu = \big(1 + \sum_{k\ge1}(a_k\cos k\theta + b_k\sin k\theta)\big)/2\pi\)
on the great circle,}
\[\iint G\,d\mu\,d\mu = \frac{I[\mu]}{8\pi^2}, \qquad I[\mu] = -\iint\ln|e^{ia} - e^{ib}|\,d\mu\,d\mu = \sum_{k\ge1}\frac{a_k^2 + b_k^2}{4k} \ge 0. \tag{4.1}\]
\emph{Voiculescu's free entropy of a measure on the unit circle is
\(\chi[\mu] = \iint\ln|z - w|\,d\mu\,d\mu = -I[\mu] \le 0\) (Hiai and
Petz 2000), with equality only for the uniform density. So the
biharmonic energy of a density on a great circle is \(-\chi/8\pi^2\),
and the density of least energy is the one of greatest free entropy, the
Haar density.}

\emph{Proof.} Insert the Fourier series
\(-\ln(2\sin\tfrac\theta2) = \sum_{k\ge1}\cos k\theta/k\); each
\(\cos k(a - b)\) contributes \((a_k^2 + b_k^2)/4\). So \(I[\mu] = 0\)
only when every \(a_k\) and \(b_k\) vanishes. \(\square\) \emph{(test
608 P5: \(a = (0.4, -0.25, 0.15)\), \(I = 0.0496875\) by quadrature
against the series; \(I = 0\) for the uniform density)}

Section 3's gas and this section's density are the same object at two
resolutions. The empirical measure of the \(\beta = 2\) charges
concentrates on the uniform density as \(N \to \infty\), with
large-deviation rate governed by \(I\) (Hiai and Petz 2000).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{electrons-in-a-magnetic-field-the-hopf-base}{%
\subsection{5. Electrons in a magnetic field: the Hopf
base}\label{electrons-in-a-magnetic-field-the-hopf-base}}

Write the unit three-sphere as \(|u|^2 + |v|^2 = 1\) in \(\mathbb C^2\).
The Hopf map
\(n = (2\,\mathrm{Re}\,u\bar v, 2\,\mathrm{Im}\,u\bar v, |u|^2 - |v|^2)\)
sends it onto the unit two-sphere, with circles as fibres. (As a
Riemannian quotient of the unit \(S^3\) the base has radius
\(\tfrac12\); (5.1) is stated for the unit sphere on which \(n\) lies.)

\textbf{Proposition 5.1 (the lowest Landau level).} \emph{(a) The
holomorphic monomials \(u^av^{N-a}\), \(a = 0, \ldots, N\), are harmonic
on \(\mathbb R^4\) and of degree \(N\). They are \(N + 1\) of the
\((N + 1)^2\) harmonics at that level, the monopole harmonics of charge
\(N\) (Wu and Yang 1976), and so the lowest Landau level on Haldane's
sphere with \(N\) flux quanta.} \emph{(b) Filling the level with
\(N + 1\) fermions gives the Slater determinant
\(\det[u_j^av_j^{N-a}]_{0\le a\le N,\,1\le j\le N+1} = \pm\prod_{1\le j<k\le N+1}(u_jv_k - u_kv_j)\),
and}
\[|u_jv_k - u_kv_j|^2 = \frac{1 - n_j\cdot n_k}2 = \frac{|n_j - n_k|^2}4, \tag{5.1}\]
\emph{so the filled level's \(|\text{Slater}|^2\) is
\(\prod_{j<k}|n_j - n_k|^2\) up to a constant: the \(\beta = 2\)
two-dimensional Coulomb gas on the base sphere (Caillol 1981).}
\emph{(test 608 P6)}

By Proposition 2.2(b), the kernel (2.1) restricted to a great two-sphere
is the round two-sphere's Coulomb kernel, the logarithm of the chord.
The Hopf base is a round two-sphere carrying the same kernel in its own
chord, (5.1), so the \(\beta = 2\) gas of that kernel is the filled
Landau level. The identification is between two round two-spheres with
one kernel; the Hopf base is not a restriction of the three-sphere's
kernel.

\textbf{Proposition 5.2 (the magnetic field is a rotation).} \emph{The
rigid rotation of \(S^3\) along its Hopf fibres,
\(\xi = (-x_2, x_1, -x_4, x_3)\), the phase rotation of
\(u = x_1 + ix_2\) and \(v = x_3 + ix_4\), is a unit field on \(S^3\).
With the outward orientation
\(\mathrm{vol}_{S^3} = \iota_x(dx_1\wedge dx_2\wedge dx_3\wedge dx_4)\),
its 1-form \(\alpha\) has
\(d\alpha = 2(dx_1\wedge dx_2 + dx_3\wedge dx_4)\) and
\(\alpha\wedge d\alpha = 2\,\mathrm{vol}_{S^3}\), so
\(\mathrm{curl}\,\xi = 2\xi\): a Beltrami field. Up to normalisation,
\(d\alpha\) is the curvature of the Hopf connection, the uniform
magnetic field of Haldane's problem on the base.} \emph{(test 608 P7)}

So the same \(\beta = 2\) gas has an electric description (charges with
a logarithmic repulsion, Section 3) and a magnetic one (electrons in a
uniform field, whose field is the vorticity of a rigid rotation of the
three-sphere). The magnetic reading is the familiar one from rotating
condensates, where rotation plays the part of a magnetic field. Here the
rotation is the three-sphere's own Clifford rotation. The choice of
orientation that picks holomorphic over antiholomorphic harmonics, the
lowest level of one sign of field or the other, is the choice between
the two \(SU(2)\) factors of \(SO(4)\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{6. Summary}\label{summary}}

One logarithm, the four-dimensional Coulomb kernel
\(-\tfrac1{8\pi^2}\ln|x|\), restricted to a round three-sphere, is:

\begin{itemize}
\tightlist
\item
  a log-correlated field with precision \(4P_3\), down to its great
  spheres and circles;
\item
  Dyson's circular log-gas on each great circle;
\item
  at \(\beta = 2\), free fermions and Haar unitaries;
\item
  for densities, minus Voiculescu's free entropy;
\item
  through the Hopf fibration, Haldane's lowest Landau level and the
  two-dimensional plasma on the base, in the magnetic field of the
  sphere's own rotation.
\end{itemize}

These are not rival models of one system. They are one kernel in one
geometry, read in five sets of variables.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Script.} \texttt{test\_608\_one\_logarithm.py} (Python 3, sympy,
numpy, scipy), 7 groups, 10 checks, all pass. Its docstring registers
each check before the run. The run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & P1 (exact) \\
Proposition 2.2 (b), (c) & P2, P3 (Funk--Hecke quadrature) \\
Proposition 2.2 (a) & cited: {[}S1{]} (its test 606 P2) \\
Proposition 3.1 & P4 (Vandermonde; \(N = 3\) quadrature; Haar sampling;
Diaconis and Shahshahani 1994 cited) \\
Proposition 4.1 & P5 (quadrature against the series) \\
Proposition 5.1 & P6 (exact harmonicity; determinant and (5.1)
numerically) \\
Proposition 5.2 & P7 (exact) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification script. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by the script here or is a cited result.
All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  W. Beckner, \emph{Sharp Sobolev inequalities on the sphere and the
  Moser--Trudinger inequality}, Ann. of Math. 138 (1993) 213--242.
\item
  J. M. Caillol, \emph{Exact results for a two-dimensional one-component
  plasma on a sphere}, J. Physique Lett. 42 (1981) L245--L247.
\item
  P. Diaconis and M. Shahshahani, \emph{On the eigenvalues of random
  matrices}, J. Appl. Probab. 31A (1994) 49--62.
\item
  B. Duplantier, R. Rhodes, S. Sheffield and V. Vargas,
  \emph{Log-correlated Gaussian fields: an overview}, in \emph{Geometry,
  Analysis and Probability}, Progr. Math. 310, Birkhäuser, 2017,
  arXiv:1407.5605.
\item
  F. J. Dyson, \emph{Statistical theory of the energy levels of complex
  systems. I}, J. Math. Phys. 3 (1962) 140--156.
\item
  P. J. Forrester, \emph{Log-Gases and Random Matrices}, Princeton
  University Press, 2010.
\item
  F. D. M. Haldane, \emph{Fractional quantization of the Hall effect: a
  hierarchy of incompressible quantum fluid states}, Phys. Rev.~Lett. 51
  (1983) 605--608.
\item
  F. Hiai and D. Petz, \emph{The Semicircle Law, Free Random Variables
  and Entropy}, Mathematical Surveys and Monographs 77, American
  Mathematical Society, 2000.
\item
  R. B. Laughlin, \emph{Anomalous quantum Hall effect: an incompressible
  quantum fluid with fractionally charged excitations}, Phys. Rev.~Lett.
  50 (1983) 1395--1398.
\item
  R. J. Riegert, \emph{A non-local action for the trace anomaly}, Phys.
  Lett. B 134 (1984) 56--60.
\item
  D. Voiculescu, \emph{The analogues of entropy and of Fisher's
  information measure in free probability theory, I}, Commun. Math.
  Phys. 155 (1993) 71--92.
\item
  T. T. Wu and C. N. Yang, \emph{Dirac monopole without strings:
  monopole harmonics}, Nucl. Phys. B 107 (1976) 365--380.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}S1{]} \emph{The round three-sphere in flat four-space: one operator
  fixes its Jacobi operator, Branson's conformal powers, the trace of
  the ambient free field and the Fisher metric of its conformal family}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322817}{10.5281/zenodo.24322817}.
\item
  {[}S5{]} \emph{Nodes, density and potential on a closed three-sphere:
  the Poisson equation of a closed universe as a collective field}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322827}{10.5281/zenodo.24322827}.
\end{itemize}

\end{document}